\documentclass[11pt,letterpaper]{article}
\usepackage[left=1.12in,right=1.12in,top=1in,bottom=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,pdfauthor={Eric Dwares},pdftitle={An alternative computer-assisted proof of C(15,6,3) = 31 via maximum pair multiplicity}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\head}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\zm}{https://github.com/zachmayer/covering-15-6-3}
\newcommand{\shaZ}{1b45580a8dc3b4d2afa1baac8ba2142571f9f4fb}
\newcommand{\code}[1]{\texttt{#1}}
\begin{document}
\begin{center}
{\LARGE An alternative computer-assisted proof of\\[3pt]
$C(15,6,3)=31$ via maximum pair multiplicity\par}
\medskip
{\large \href{https://orcid.org/0009-0003-5827-8056}{Eric Dwares}\par}
\smallskip
{\small 21 December 2026\quad$\cdot$\quad Version 1.0\par}
\end{center}
\begin{center}\textbf{Abstract}\end{center}
\vspace{-0.6em}
\begin{quotation}\normalsize
\noindent
We give an alternative computer-assisted proof of $C(15,6,3)=31$, a
result previously reported by Zach Deane-Mayer. In a hypothetical covering
with 30 blocks, choose two points that occur together as often as possible.
Their multiplicity $m$ lies between 5 and 8. Matching the two point links
on their common blocks leaves $6+m$ blocks to determine on 13 points.
For $m=5$, ordering the patterns of the shared blocks
reduces the number of link pairs to examine from
$5{,}687{,}227{,}122$ to $48{,}289{,}053$ with the same symmetry
convention. Direct enumeration excludes every completion.
\end{quotation}

\section{The result and the method}
A $(15,6,3)$ covering is a family of six-element subsets of a
fifteen-element set in which every triple occurs at least once. Call
these subsets \emph{blocks} and write $C(15,6,3)$ for the least number
of blocks in a covering. Removing a point from each block that
contains it gives the \emph{link} at that point.
\begin{theorem}\label{t:main}
$C(15,6,3)=31$.
\end{theorem}
\noindent
Deane-Mayer reported this equality in a GitHub commit dated
3 November 2026~\cite{zdm}. His proof orders the 28,162 isomorphism
classes of possible point links. He fixes a point whose link comes first
among those in a putative covering. This restricts every other point
to a suffix of the list. After further tests at a second point, his
programs encode the remaining conditions as Boolean satisfiability
problems and check refutations in LRAT format.

Here we start with a \emph{pair} and classify the blocks common to its
two endpoints. We can recognize the shared pattern of each competing
pair at either endpoint from that endpoint's link alone. This observation
lets us restrict both lists before taking their product. After a match,
we fill all remaining blocks through one point at a time. The proof
uses neither Deane-Mayer's catalog nor his SAT calculations.

The two arguments share the degree count and the idea of choosing a
least object in the whole covering. For other uses of point links see
Gippini Requeijo~\cite{gip} and Krug~\cite{krug}. The use of two links
also occurs in the author's proof for $C(16,7,3)$~\cite{ed}.
A separate calculation for $(15,6,3)$ rules out coverings with 30 blocks
invariant under a 15-cycle~\cite{cyclic}. We assume no symmetry of the
covering.

The table at Leaps in Bounds still listed the bounds 30 and 31 on
21 December 2026~\cite{lib}. Our purpose is to give an alternative proof of
the lower bound 31, with an explicit enumeration of the remaining
blocks once the two links have been matched.

\newpage
\section{The two endpoints}
\head{A covering with 31 blocks}
Gordon, Kuperberg and Patashnik~\cite[Table I, reference 17]{gkp}
trace the upper bound to a 1983 Sofia lotto table cited by D.~T.~Todorov.
We use the La Jolla construction~\cite{lj}, in the order given by
Leaps in Bounds~\cite{lib}. Each string denotes a block, with
$A,\ldots,F$ standing for $10,\ldots,15$.
\begin{center}
\begin{tabular}{@{}*{4}{c}@{}}
\texttt{1239AE} & \texttt{1247BD} & \texttt{12569A} & \texttt{1268CF}\\
\texttt{134ABC} & \texttt{1358AD} & \texttt{1367AF} & \texttt{1456BF}\\
\texttt{1489BE} & \texttt{1578CD} & \texttt{1579CE} & \texttt{169DEF}\\
\texttt{23459F} & \texttt{234DEF} & \texttt{2358CE} & \texttt{2367BE}\\
\texttt{24569D} & \texttt{248ACD} & \texttt{257ABF} & \texttt{2789BC}\\
\texttt{345678} & \texttt{3589BF} & \texttt{3679CD} & \texttt{36BCDF}\\
\texttt{456ACE} & \texttt{4678EF} & \texttt{479ABE} & \texttt{479ACF}\\
\texttt{5BCDEF} & \texttt{689ABD} & \texttt{78ADEF}\\
\end{tabular}
\end{center}
The union of the sets of triples in these blocks has size
$455=\binom{15}{3}$. We turn to the lower bound.

\begin{lemma}\label{l:rigid}
If at most 30 blocks suffice, there are exactly 30 distinct blocks.
Each point lies in twelve blocks. The largest number $m$ of blocks
containing a given pair satisfies $5\le m\le 8$.
\end{lemma}
\begin{proof}
Write $d_x$ for the degree of $x$ and $\lambda_{xy}$ for the multiplicity
of the pair $xy$. Each block through $xy$ supplies only four of the
thirteen possible third points. The usual count~\cite{sch} gives
\[
  \lambda_{xy}\ge 4,\qquad
  5d_x=\sum_{y\ne x}\lambda_{xy}\ge 56,\qquad d_x\ge 12.
\]
At least $15\cdot12/6=30$ blocks are needed. A repeated block in a
family of 30 could be deleted, a contradiction. Equality forces all
degrees to be twelve, as also observed in~\cite{log,zdm}. Hence
\begin{equation}\label{eq:excess}
               \sum_{y\ne x}(\lambda_{xy}-4)=4
\end{equation}
at every point. At least one summand is positive and none exceeds four.
\end{proof}

\head{The decomposition}
Choose $xy$ attaining $m$, breaking ties as in Section~\ref{s:join}
when $m=5$. Let $U$ be the other thirteen points. The \emph{link} at
$x$ consists of the twelve blocks through $x$ with $x$ removed. These
five-sets cover all pairs outside $x$. Its $m$ rows containing $y$
give four-sets on $U$ after deleting $y$. Call them the \emph{shared
rows}. The $12-m$ other rows are private to $x$.

Match this link with a link at $y$ having the same shared rows on the
same labels. Counting each shared row once fixes $24-m$ blocks and
covers every triple meeting either endpoint. The $6+m$ remaining
blocks must lie entirely in $U$. For example, when $m=5$ we know
five common blocks and seven private blocks at each endpoint. This
leaves eleven blocks on thirteen points.

\newpage
\section{Enumerating a marked link}\label{s:gen}
Distinguish $y$ in the link at $x$. Index the twelve rows from zero and
write $D_j$ for the set of row indices containing the point in column
position $j$. A support $D$ has mask $\sum_{r\in D}2^r$. Put the support
$Y$ of $y$ on the first $m$ rows. All fourteen supports intersect
pairwise, and every row has five entries. By~\eqref{eq:excess}, the
other thirteen supports have sizes from four to $m$ and total excess
$8-m$ over four.

\begin{lemma}\label{l:order}
Every marked link has a representation satisfying both rules below.
\begin{enumerate}
\item Place the supports larger than four first, then those of size four.
Within each group use nondecreasing keys
$(|D\cap Y|,\operatorname{mask}(D))$.
\item Within each consecutive run of rows identical on the columns
already placed, including $Y$, the next support uses an initial segment.
\end{enumerate}
\end{lemma}
\begin{proof}
Among row orders preserving $Y$ as a set, take the lexicographically
least concatenation of the two sorted key lists. Suppose a support uses
a later row and skips an earlier one in the same run. Swapping the two
fixes all earlier supports and decreases the current mask without changing
the shared weight. Sorting the groups again can only decrease the list
further or leave it unchanged. This contradicts minimality.
\end{proof}

\head{The enumeration}
Try each next support in this form. Larger supports consume their full
excess first. At most four such columns, including $Y$, can occur.
Require positive intersections with all previous columns. A full row
cannot take the next point, and a row with as many free places as
unplaced points must take it. If $s$ columns of size four remain,
including the current one, and this one uses $h$ shared rows, those
rows together must have at least $sh$ free places by the key order.

For each position $j$ the completed link satisfies
\begin{equation}\label{eq:budget}
  \sum_{\ell\ne j}\bigl(|D_j\cap D_\ell|-1\bigr)=4|D_j|-13.
\end{equation}
Indeed each row in $D_j$ has four other entries. The sum runs over
\emph{positions}. Even when $D_\ell=D_j$, a different position
contributes $|D_j|-1$. All terms are nonnegative, so a partial sum
exceeding the right side rules out the prefix.

We allow equal keys and repeated rows. For each completed link we check every row
size, support size, intersection and the total excess. Lemma~\ref{l:order}
and the necessity of the tests prove that each marked link occurs
up to relabeling. Several leaves may represent the same link.

\head{Implementation}
The recursion records the unused part of~\eqref{eq:budget} for each
column. On adding a support, it debits both positions for each new
intersection and restores those amounts on backtracking. Within each group the key
of the current column is an inclusive lower bound for the next key. The tied-row rule is applied afresh at each step,
since adding a column can split a run.

\newpage
\section{Matching the two links}\label{s:join}
Restrict the thirteen columns on $U$ to the shared rows. For each
permutation of these rows sort the thirteen resulting masks. Their
lexicographically least list $b$ is the \emph{pattern} of $xy$.
Use this order to label $U$. An \emph{extension} of $b$ records the
private rows on these labels, sorted by decreasing incidence vector
with the first point most significant.

\head{Recovering labelings}
Try every permutation of the shared rows that preserves the multiset of
restricted masks. For each, try all bijections between equal masks in the
permuted and original lists. These are precisely the point permutations
preserving the family of shared rows, since any such permutation matches
those rows in some order. Apply them to the private family, sorting its
rows again. The resulting orbit is one marked class. Take its least
private mask list as representative.

\head{A choice common to both endpoints}
When $m=5$, equation~\eqref{eq:excess} makes the graph of fivefold pairs
4-regular. Fix a total order on patterns and choose $xy$ of least pattern
among all thirty edges. At $x$ each of the other three weight-five
columns identifies all five rows for a competing edge $xz$. Delete $z$
from those rows, keeping $y$ when present, and compute the pattern of
$xz$. Discard the extension if any such pattern precedes $b$. Use the
same test at $y$ and retain ties. This comparison is invariant under
relabeling. The global choice ensures that both endpoint links survive,
even though neither link sees the entire graph.

\begin{prop}\label{p:join}
For each $b$ it suffices to join one representative of each retained
class at $x$ with every retained labeled extension at $y$.
\end{prop}
\begin{proof}
Give the shared rows of a hypothetical covering the fixed pattern $b$.
A permutation carrying the first extension to its representative acts
on both extensions together. The second image still occurs in its list.
By Section~\ref{s:gen} the lists cover every choice. For $m=6,7,8$ there
is no least-pattern test.
\end{proof}

\head{Why relative labels matter}
For $m=7$ label $U$ by $1,\ldots,9,A,B,C,D$. The following rows omit
their respective endpoints.
\begin{center}
\begin{tabular}{@{}ll@{}}
Shared & \texttt{124B\quad 358B\quad 468A\quad 579A\quad 679B\quad 89CD\quad ABCD}\\
Private $P$ & \texttt{1239A\quad 1256D\quad 1278C\quad 3456C\quad 3479D}
\end{tabular}
\end{center}
The transposition $\tau=(C\,D)$ preserves every shared row but changes
$P$. Thus $P$ and $\tau P$ represent the same marked class. Yet the
joins $(P,P)$ and $(P,\tau P)$ are inequivalent with the pair distinguished.
Equality of the two private families is preserved by simultaneous
relabeling and by exchanging endpoints. In particular, \texttt{1256D}
belongs to $P$ while its image \texttt{1256C} does not.

\newpage
\section{Completing a join}\label{s:end}
Let $S$ be the active points and $R$ the number of unfilled blocks.
Initially $S=U$ and $R=6+m$. Every uncovered triple lies in $S$.
Write $d_i'$ for twelve minus the fixed degree of $i\in S$. A completion
requires $0\le d_i'\le R$ and $\sum_{i\in S}d_i'=6R$. The latter identity
holds initially by counting the fixed blocks and is preserved at every
step below.

Let $f_{ij}$ count fixed meetings of $i,j$ and $a_{ij}$ count uncovered
triples containing them. The number $u_{ij}$ of remaining meetings satisfies
\begin{equation}\label{eq:interval}
 L_{ij}:=\max\{4-f_{ij},\lceil a_{ij}/4\rceil,d_i'+d_j'-R\}
 \ \le u_{ij}\le\min\{m-f_{ij},d_i',d_j'\}.
\end{equation}
The lower bounds follow from minimum multiplicity, third-point capacity
and inclusion--exclusion on the $R$ rows. Each remaining row through
$i$ supplies five partners, so the slack
\[
 s_i=5d_i'-\sum_{j\in S\setminus\{i\}}L_{ij}
     =\sum_{j\in S\setminus\{i\}}(u_{ij}-L_{ij})
\]
is nonnegative. Reject an empty interval or negative slack. Tighten
the upper bound further to at most $L_{ij}+\min(s_i,s_j)$.
This follows because $u_{ij}-L_{ij}$ is a nonnegative summand in
both slacks.

\begin{lemma}\label{l:pivot}
For a point $p$ of remaining degree $k\le 5$, the following step
preserves at least one branch of every possible completion, up to row
permutation.
\end{lemma}
\begin{proof}
Put the $k$ blocks through $p$ first. For each $i\ne p$ in $S$, try
each support $T_i$ on these rows with size in the tightened interval
for $u_{pi}$. Spend $|T_i|-L_{pi}$ of the available $s_p$, using exactly
$s_p$ in total. If $pij$ is uncovered, require $T_i\cap T_j\ne\varnothing$.
Fill five places besides $p$ on each row, enforcing the full and mandatory
row tests of Section~\ref{s:gen}.

Choose an unassigned point with fewest possible supports, breaking ties
by most outstanding triple constraints and then by label. This choice
does not change under permutation of rows identical so far. Within each
consecutive run of such rows we can move the next support to an initial
segment without changing earlier assignments.

Append the filled blocks, remove $p$ from $S$ and decrease $R$ by $k$.
All triples through $p$ are covered, and future blocks avoid $p$. If
$k=0$, the pair tests already force every triple through $p$ to be
covered. The sole support is empty and the active set still shrinks.
\end{proof}

\noindent
The program applies the numerical tests \emph{before} the stopping
rules. A surviving state with $R=0$ signals a possible solution. A
surviving state with $R>0$ and no supported pivot signals an incomplete
search. Either event aborts the exclusion.

\newpage
\section{Enumeration and verification}\label{s:results}
The first table counts links before the least-pattern test. Leaves may
repeat a class. A labeled extension retains the labels within the fixed
pattern, with the order of private rows removed.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$m$ & Leaves & Patterns & Marked classes & Labeled extensions\\
\midrule
8 & 0 & 0 & 0 & 0\\
7 & 50 & 16 & 16 & 18\\
6 & 19,603 & 1,023 & 3,620 & 11,545\\
5 & 369,898 & 341 & 92,842 & 2,378,591\\
\bottomrule
\end{tabular}
\end{center}

For $m=5$, write $c_b,n_b$ for the numbers of marked classes and
labeled extensions of pattern $b$. Write $c'_b,n'_b$ for the counts
after the least-pattern test. It retains 26,044 classes and 392,010
labeled extensions across 335 patterns. To isolate the effect of this
test, use the convention of Proposition~\ref{p:join} on both lists,
with one representative at the first endpoint and all labelings at the
second. The respective numbers of joins are
\[
   \sum_b c_b n_b=5{,}687{,}227{,}122,\qquad
   \sum_b c'_b n'_b=48{,}289{,}053 .
\]
The first sum is computed from the catalog sizes without running the
completion search. The second depends on the chosen total order.
The supplement gives the order and all four counts for every pattern.

\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$m$ & Joins & Failed \eqref{eq:interval} & Negative slack & First pivots\\
\midrule
8 & 0 & 0 & 0 & 0\\
7 & 18 & 0 & 13 & 5\\
6 & 245,528 & 118,472 & 72,038 & 55,018\\
5 & 48,289,053 & 34,115,726 & 3,534,385 & 10,638,942\\
\midrule
Total & 48,534,599 & 34,234,198 & 3,606,436 & 10,693,965\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Conclusion of the proof of Theorem~\ref{t:main}]
The last three columns partition the joins at the first step. There
were 981,242 calls for a second pivot and 2,797 for a third. All 568
states reaching ten active points failed the numerical tests before a
fourth pivot. Neither stopping rule was triggered. Thus no join extends
to a covering, by Lemma~\ref{l:pivot}. Proposition~\ref{p:join} and
Lemma~\ref{l:rigid} exclude all coverings with at most 30 blocks. The
construction in Section~2 attains 31.
\end{proof}

\head{A second computation}
For $m=5$ a separate generator starts with the shared rows and recovers
the same 2,378,591 labeled extensions. A different pattern order, endpoint
exchange and symmetries fixing the first extension give 15,659,154 joins.
A second completion program excludes the 3,076,040 passing the initial
tests. For $m=6,7$ this program takes all unordered pairs with repetition
from the primary labeled catalogs, excluding 1,517,294 and 20 joins,
respectively. Both use the same residual inequalities. The case
$m=8$ rests on the primary enumeration.

\newpage
\section{Reproducing the computation}
The \href{https://doi.org/10.5281/zenodo.25506934}{verification archive}~\cite{software}
contains the programs, the construction, both orders, the pattern census
and reference logs. From the extracted directory run
\begin{quote}\ttfamily
sha256sum -c SHA256SUMS\\
python3 check.py 6\\
python3 extra/check\_extra.py 6
\end{quote}
The integer specifies the number of workers. The first Python command
checks the construction, regenerates the marked links, verifies the
counts for every pattern and performs the exclusion. The second runs
the additional calculation. Each solver also recovers solutions to
372 satisfiable local problems. Ten of these have ten unfilled blocks
and require a first pivot of degree five.

The proof depends on the correctness of the enumeration programs and
their execution. The checksums identify the data and the outputs.
Completeness relies on the arguments in Sections~\ref{s:gen}--\ref{s:end}
and their implementation. The supplement contains no formal proof or
SAT certificates.

\head{Use of AI}
OpenAI ChatGPT helped develop the mathematical arguments, wrote and ran
the verification programs, and drafted the text. A separate ChatGPT
session checked the argument and performed additional computations.
OpenAI Codex assisted with revision and verification.
No part of the contribution has been checked and understood by a human.

\end{document}